\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,array,tikz}
\usepackage[hmargin=1in,vmargin=0.9in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}
\hypersetup{pdfauthor={Dave Goel},pdftitle={Three or more positive limit cycles in a planar quadratic mass-action system surround the same equilibrium}}
\newtheorem*{theorema}{Theorem A}
\newtheorem*{corollaryb}{Corollary B}
\newtheorem*{propositionc}{Proposition C}
\newtheorem{lemma}{Lemma}
\newcommand{\K}{K^\circ}
\newcommand{\Snet}{\mathbb S_2}
\title[Limit cycles in planar quadratic mass-action systems]{Three or more positive limit cycles in a planar quadratic mass-action system surround the same equilibrium}
\author{Dave Goel}
\dedicatory{\upshape First version: December 11, 2026. This version (1.91): December 11, 2026.}
\begin{document}
\begin{abstract}
How can the limit cycles of a planar quadratic mass-action system be
distributed among its equilibria? We prove that if cycles in the open
positive quadrant surround two different equilibria, exactly one
surrounds each, even when the cycles are nonhyperbolic. Thus any
three or more positive limit cycles surround the same equilibrium.
Building on Zegeling's distribution theorems for quadratic fields,
we obtain the result from the signs of the vector field on the axes,
without prescribing the number of equilibria. We give rigorous
enclosures for the two cycles of an eleven-reaction network
with rational rates and show that eight reactions suffice for one
positive cycle around each of two equilibria.
\end{abstract}
\maketitle
\raggedbottom

\section{Introduction}
Can a chemical reaction network have two limit cycles around one
equilibrium and a third around another? We prove that this is
impossible for two species under mass action when each reactant
complex contains at most two molecules. We count only cycles lying
entirely in the open positive quadrant and call them \emph{positive}.
Products may contain any number of molecules.

An unrestricted planar quadratic field can even have three cycles around one equilibrium and a
fourth around another, as the examples of Chen and Wang \cite{CW}
and Shi \cite{Shi} show. Escher obtained three coexisting cycles in the chemical class
in 1981. We base this attribution on Escher's abstract \cite{E}
and \cite[Lemma~6]{CE}, as the full text of \cite{E} was unavailable to us. In their 2025
paper Craciun and Erban \cite[\S1]{CE} ask which numbers and
configurations of cycles can occur in chemical systems of given
order. Our result determines the arrangement whenever two distinct
equilibria are surrounded. In particular, all three of Escher's
cycles must enclose the same equilibrium.

Write $K=[0,\infty)^2$ and $\K=(0,\infty)^2$. A limit cycle is an
isolated periodic orbit. We count it once, whatever its multiplicity.
In a quadratic field each limit cycle encloses precisely one
equilibrium, and the cycles enclosing the same equilibrium form a
\emph{nest} \cite[\S1]{Z}. At most two nests occur.

\begin{theorema}
Let $F=(P,Q)$ be a real polynomial field of degree at most two satisfying
\begin{equation}\label{faces}
 P(0,y)\geq 0\quad(y\geq 0),\qquad Q(x,0)\geq 0\quad(x\geq 0).
\end{equation}
If two distinct nests contain limit cycles in $\K$, each contains
exactly one limit cycle in $\K$.
\end{theorema}

\noindent
The normal component may vanish on an entire axis. The mass-action
systems above form the class $\Snet$ of \cite{CE} and satisfy
\eqref{faces}. Theorem A is sharp. An eleven-reaction example has
one repelling and one attracting cycle around different foci.
An affine change realizes the same dynamics with eight reactions.
The maximum number of positive cycles in a single nest remains open.
\newpage
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,inner sep=1pt]
  \definecolor{nestgreen}{RGB}{0,107,69}
  \definecolor{nestrule}{RGB}{177,40,28}
  \definecolor{nestgrey}{RGB}{91,94,99}
  \tikzset{
    known/.style={draw=nestgreen!77!black,line width=1.05pt,fill=nestgreen!10},
    ruled/.style={draw=nestrule!65,fill=nestrule!10,line width=.8pt},
    open/.style={draw=nestgrey,fill=nestgrey!10,densely dashed,line width=.8pt},
    newrule/.style={draw=nestrule,fill=nestrule!22,line width=1.4pt},
    certain/.style={draw=nestgreen,fill=nestgreen!22,line width=1.65pt}}
  \node[font=\bfseries] at (0,2.30) {Two occupied nests in the open positive quadrant};
  \node at (-3.50,1.67) {\textbf{Before}\quad General quadratic bound};
  \node at (3.50,1.67) {\textbf{After}\quad With the axis inequalities};
  \draw[black!30] (0,1.95)--(0,-1.57);
  \foreach \location/\extra/\inner/\nestcount in
    {-5/open/known/{1 or more},-2/ruled/known/{Exactly 1},
      2/newrule/certain/{Exactly 1},5/ruled/known/{Exactly 1}}{
    \begin{scope}[shift={(\location,0)}]
      \draw[\extra,rotate=15] (0,0) ellipse (1.23 and .91);
      \draw[\inner,rotate=15] (0,0) ellipse (.69 and .48);
      \fill (0,0) circle (1.65pt);
      \node at (0,-1.30) {\nestcount};
    \end{scope}
  }
  \node[font=\large\bfseries,text=nestgrey] at (-3.94,.94) {?};
  \foreach \location/\tone in {-2/65,2/100,5/65}{
    \begin{scope}[shift={(\location,0)}]
      \draw[nestrule!\tone,line width=1.55pt,line cap=round]
        (.74,.59)--(1.08,.93) (.74,.93)--(1.08,.59);
    \end{scope}
  }
  \node[font=\footnotesize] at (0,-2.03)
    {$\bullet$ equilibrium\qquad Inner loop = one cycle\qquad
    \textcolor{nestgrey}{\textbf{?}} extra cycle not excluded\qquad
    \textcolor{nestrule}{$\boldsymbol{\times}$} extra cycle excluded};
\end{tikzpicture}
\caption{Positive limit cycles in two nests, ordered by decreasing count.
The outer loops test for a second cycle. The general quadratic
bound excludes it in at least one nest. Under the axis inequalities
Theorem A excludes it in both. The curves are schematic.}\label{fig:nests}
\end{figure}

\begin{table}[!ht]
\caption{Positive cycles in two occupied nests. Counts are in decreasing order.}\label{tab:counts}
\centering\small
\begin{tabular}{@{}p{.46\linewidth}@{\hspace{.045\linewidth}}p{.46\linewidth}@{}}
\toprule
\textbf{Before} & \textbf{After (this paper)}\\
\midrule
The general quadratic theorem \cite{Z,Zhang} gives $(k,1)$ with
$k\geq1$. &
The axis inequalities force $(1,1)$, attainable with eight reactions.\\[5pt]
With four distinct real finite equilibria, two occupied nests
have counts $(1,1)$ \cite{Z,ZK}. &
No extra hypothesis on the number or simplicity of equilibria is
needed under \eqref{faces}.\\
\bottomrule
\end{tabular}
\end{table}

Figure~\ref{fig:nests} and Table~\ref{tab:counts} compare the two bounds. Zegeling \cite{Z} supplied a proof of the general distribution
theorem filling gaps in Zhang's argument \cite{Zhang}. The stronger
four-equilibrium theorem suggests a route to Theorem A.
Suppose two positive cycles surround one equilibrium and a third
surrounds another. Fix one cycle from each nest. Even when a small perturbation destroys an orbit,
the field still winds once along its old contour. Make the axis inequalities strict and choose a
generic nearby quadratic field. The two disjoint interiors
contribute index two, whereas a sufficiently large coordinate
triangle has boundary index at most one. This forces a third real
equilibrium. B\'ezout's theorem gives four intersections in all,
and nonreal intersections occur in conjugate pairs. Persistence
and splitting then recover the forbidden distribution in a field
with four real equilibria.

Let $S(2)$ denote the supremum of the number of positive limit
cycles in $\Snet$.
\begin{corollaryb}
Every system in $\Snet$ with at least three positive limit cycles
has them all around one equilibrium. In particular, $S(2)\geq4$ if
and only if some system in $\Snet$ has at least four positive limit
cycles around a single equilibrium.
\end{corollaryb}

Indeed, there are at most two nests, and Theorem A permits only
two positive cycles if both nests contain any. Since the counts
are integers, $S(2)\geq4$ requires a system with at least four.
Section~\ref{charts} recovers Escher's lower bound $S(2)\geq3$
\cite[Lemma~6]{CE} by retaining three cycles of Shi's example (the Songling system) in mass-action coordinates. No affine chart satisfying
\eqref{faces} can place both of its foci in $\K$.

\begin{propositionc}
An eleven-reaction system in $\Snet$ with rational rates has exactly
two limit cycles, one repelling around $(1,2)$ and one attracting
around $(2,3)$. Both are hyperbolic and positive. An eight-reaction
system also realizes one positive limit cycle in each nest.
\end{propositionc}

For two positive cycles with disjoint interiors, the minimum
number of reactions lies between five and eight if reactant
complexes have size at most two and product complexes at most
three (Section~\ref{discussion}).
\newpage

\section{Mass action and the signs on the axes}
Let $x,y$ be the concentrations of species $X,Y$. The contribution
to $(\dot x,\dot y)$ of a reaction with rate constant $\kappa>0$ is
\[
 iX+jY\longrightarrow kX+\ell Y
 \qquad\longmapsto\qquad \kappa x^iy^j(k-i,\ell-j),
\]
where $i,j,k,\ell$ are nonnegative integers. We allow the empty complex
and require $i+j\leq2$. If one also imposes $k+\ell\leq2$, the
resulting smaller class $\mathbb M_2$ admits no limit cycles
\cite{CE,Pota,ST}.

A polynomial pair $(P,Q)$ of degree at most two can be realized in
$\Snet$ precisely when every coefficient of $P(0,y)$ and of $Q(x,0)$
is nonnegative. This is the H\'ars--T\'oth criterion
\cite[Theorems 3.1--3.2]{HT} in this setting. Indeed, a reaction
consuming $X$ must have $X$ among its reactants, and similarly for
$Y$. Conversely, for each nonzero term in each component use its
exponents as the reactant complex. Add or remove one molecule of
the corresponding species according to the sign, with the absolute
coefficient as rate. The coefficient conditions ensure that a
molecule to be removed is present. Condition~\eqref{faces} is
strictly weaker than the coefficient inequalities. A face polynomial
such as $(y-1)^2$ has a negative coefficient but takes only
nonnegative values.

\section{Two occupied nests}
In Lemmas~\ref{triangle} and~\ref{lem:four}, $F=(P,Q)$ is a real
planar polynomial field of degree at most two.
\subsection{Index on a coordinate triangle}
For $R>0$, let $T_R$ be the part of $K$ where $x+y\leq R$.
We traverse the boundary of this triangle counterclockwise.

\begin{lemma}\label{triangle}
If $F$ satisfies \eqref{faces} and has no zero on $\partial T_R$,
its winding number there is at most one.
\end{lemma}

\begin{proof}
Choose the argument of $F$ at the origin in $[0,\pi/2]$.
Continue it from the origin along the bottom side in $[0,\pi]$
and along the left side in $[-\pi/2,\pi/2]$. These continuous
branches allow tangencies. Write $\alpha,\beta$ for their values
at $(R,0),(0,R)$, respectively. Together the two sides contribute
$\alpha-\beta\leq 3\pi/2$ to the change of argument.

On the diagonal, traversed from $(R,0)$ to $(0,R)$ with affine
parameter, $P+iQ$ is a polynomial of degree at most two which
never vanishes on the segment. Each linear factor traces a line
segment missing zero. Such a segment lies in an open half-plane
bounded by a line through zero, so its change of argument has
magnitude strictly less than $\pi$. A nonzero constant contributes
zero. Thus the diagonal contributes less than $2\pi$, and the total
change is strictly less than $4\pi$. It is an integral multiple
of $2\pi$.
\end{proof}

\subsection{Four real equilibria in nearby fields}
\begin{lemma}\label{lem:four}
Suppose $F$ satisfies \eqref{faces} and has two limit cycles in $\K$
with disjoint interiors. Then $F$ is a coefficientwise limit of
quadratic fields with four distinct simple real finite equilibria.
\end{lemma}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
  \definecolor{indexgreen}{RGB}{0,98,68}
  \fill[indexgreen!6] (0,0)--(4.95,0)--(0,4.95)--cycle;
  \draw[thick] (0,0) node[below left] {$0$}--(4.95,0) node[below] {$(R,0)$}
    --(0,4.95) node[above] {$(0,R)$}--cycle;
  \draw[->,very thick] (2.20,0)--(2.67,0);
  \draw[->,very thick] (0,2.70)--(0,2.23);
  \draw[->,very thick] (2.66,2.29)--(2.32,2.63);
  \foreach \coordX/\coordY in {1.00/2.61,2.70/.92}{
    \begin{scope}[shift={(\coordX,\coordY)}]
      \draw[draw=indexgreen,fill=white,line width=1.1pt,rotate=-23] (0,0) ellipse (.78 and .53);
      \node[text=indexgreen] at (0,0) {$+1$};
    \end{scope}
  }
  \fill (1.04,.89) circle (1.75pt);
  \node[right] at (1.04,.89) {$-1$};
  \node[anchor=west,font=\bfseries] at (5.70,4.25) {Index sums for the nearby field};
  \foreach \rowY/\region/\total in
    {3.42/{Whole triangle}/{$\leq 1$},2.73/{Two contour interiors}/{$1+1=2$},
     1.86/{Remainder of the triangle}/{$\leq -1$}}{
    \node[anchor=west] at (5.70,\rowY) {\region};
    \node[anchor=east] at (12.80,\rowY) {\total};
  }
  \draw[black!50] (5.82,2.32)--(12.68,2.32);
  \node[anchor=west,align=left] at (5.70,.84)
    {At least one equilibrium of index $-1$\\lies outside both contours in the triangle.};
\end{tikzpicture}
\caption{Arrows orient the boundary of the triangle. The original cycles
serve as fixed contours for the nearby field. Their winding numbers
persist even if the curves cease to be trajectories. The dot marks
one negative-index equilibrium of the nearby field, whose zeros are simple.}\label{fig:index}
\end{figure}

\begin{proof}
Fix the two cycles as counterclockwise contours. On each the
direction of $F$ agrees everywhere with the positive tangent or
everywhere with its negative. The winding number is therefore $+1$.
The contours and their interiors lie in $\K$ by convexity. Since
$F$ is nonzero on the contours, both winding numbers persist under
small perturbations, without any requirement that the contours
remain periodic orbits.

First add $\varepsilon(1+x^2+y^2)$ to each component of $F$.
On either coordinate face the inward component is now at least
$\varepsilon(1+s^2)$, where $s\geq0$ measures distance from the
origin. Since $s\leq1+s^2$, strict positivity survives a sufficiently
small open ball of further coefficient perturbations.

In that ball choose a pair whose homogenized quadratics intersect
transversely with no common zero at infinity. Such pairs are dense.
A nonzero resultant of the leading homogeneous parts excludes a
common zero at infinity. Failure of transversality is also an
algebraic condition. The pair $x^2-1,y^2-1$ avoids both exceptions. B\'ezout's theorem gives four simple finite intersections
over $\mathbb C$. Let $\varepsilon$ and the further perturbations
tend to zero, obtaining fields $F_j$.

As in Figure~\ref{fig:index}, for each sufficiently large $j$ choose $R$ so large that the
triangle contains both contours and all zeros of $F_j$ in $K$ in
its interior. The axes are zero-free. The sum of the indices in the
triangle is at most one by Lemma~\ref{triangle}, whereas the two
interiors already contribute two. Hence there is a negative-index
equilibrium outside both contours in the triangle. We have found
at least three real intersections. Nonreal ones occur in conjugate
pairs, so all four are real.
Each interior contains an odd number of equilibria, since every simple
equilibrium has index $+1$ or $-1$ and the sum inside is $+1$.
There are four equilibria in all, with at least one outside both
interiors. Thus each interior contains exactly one equilibrium,
of index $+1$.
\end{proof}

\subsection{Persistence and splitting}
We shall use two distribution theorems for real quadratic fields on
the whole plane. Each limit cycle surrounds exactly one equilibrium,
a focus, and there are at most two nests \cite[\S1]{Z}. If both nests are occupied,
one contains just one cycle \cite[Theorem~1.2]{Z}. If there are four
distinct real finite equilibria, each occupied nest in a two-nest
configuration contains just one cycle
\cite[Theorem~5.4]{Z}, \cite{ZK}. These statements count distinct
cycles, irrespective of multiplicity \cite[Definition~1.1 and
\S6.2]{Z}.

On a short transversal write $D$ for the displacement of the first
return map. If $D$ changes sign at a cycle, choose a point on either
side with opposite displacement signs. The map remains defined on
this interval for all sufficiently close fields, and the endpoint
signs persist. Thus the displacement cannot vanish identically.
Analyticity gives an isolated sign-changing zero
between them. By shrinking the interval and the perturbation we
can confine the new orbit to any prescribed thin annulus about the
original orbit, winding once around its hole.

At a semistable cycle the isolated zero has even order. Here the two
endpoint signs agree. If a small perturbation makes the displacement at
the old zero opposite in sign to both endpoint values, the new
displacement changes sign on each side. To see which perturbations
do this, let $F_s$ be a family with $F_0=F$ and put
$H=\partial_s F_s|_{s=0}$. Along a periodic solution $z(t)$ of
period $T$, the derivative of the displacement with respect to $s$ at
$s=0$, evaluated at the original section point, is, up to a nonzero
section factor,
\[
 \int_0^T \exp\!\left(\int_t^T \operatorname{div}F(z(r))\,dr\right)
              \det(F,H)(z(t))\,dt .
\]
Indeed, for the variation $w$ starting at zero,
$\det(F,w)'=(\operatorname{div}F)\det(F,w)+\det(F,H)$.
The variation in return time adds a tangent vector, which drops out
of the determinant. Thus a determinant of one sign, nonzero except
at isolated points, suffices. In particular, for a constant rotation
$F_s=R_s F$ of the output vectors the determinant is $|F|^2$.
One sign of the angle splits the cycle.

We next split two chosen semistable cycles in distinct nests at
once. The line through the foci belongs to an isocline whose
second straight-line branch meets it strictly between the foci
\cite[Lemma~2.2 and (2.3)]{Z}. If this second line is invariant,
there is at most one limit cycle \cite[Lemma~4.2]{Z}, excluding
two nests. Otherwise, in affine coordinates $(u,v)$ the line
through the foci becomes $v=0$ and the second line becomes $u=0$.
With the foci at $(u_1,0),(u_2,0)$, where $u_1<0<u_2$,
Zegeling's form \cite[(2.4)]{Z} is
\[
 \dot u=a_{11}uv+f,\qquad \dot v=b_{11}uv+f,\qquad a_{11}>b_{11},
\]
where the shared polynomial is $f(u,v)=(1-u/u_1)(1-u/u_2)+p_1v+p_2v^2$.
Neither cycle meets $u=0$. At any intersection the two components
would be equal and nonzero, so the crossing would be transverse.
At the endpoints of a component of this line inside the cycle,
the crossings would have opposite directions. Thus $f(0,v)$ would
vanish between them, giving a second enclosed equilibrium.

Adding $s$ to both $a_{11}$ and $b_{11}$ gives determinant
$(a_{11}-b_{11})u^2v^2$. Adding $s$ to $p_1$ instead gives
$(a_{11}-b_{11})uv^2$ \cite[Lemma~6.3]{Z}.
The zeros on each cycle are isolated since an analytic cycle
cannot lie in $v=0$. The first perturbation rotates the field
the same way in both nests and the second in opposite directions.
Allowing either sign of $s$ gives all four determinant sign pairs.
The two fixed nonzero section factors merely permute the pairs, so
we can prescribe both displacement signs. We use these perturbations
only in the unrestricted quadratic class.

\subsection{Proof of Theorem A}
\begin{proof}
We may assume that $F$ has degree two and coprime components.
For an affine-linear field the time average of a periodic solution
is an equilibrium. Small dilations about it give nearby periodic
orbits. A common nonconstant factor of $P,Q$ cannot vanish on a periodic
orbit and has constant sign near it. Dividing it out gives an affine-linear
field with the same local orbit curves, possibly traversed in
reverse. The nearby orbits stay in this neighborhood, so the
original orbit cannot be isolated.

Suppose that two cycles in the open quadrant surround one equilibrium
and a third surrounds another. Thus the invariant-line case of Section~3.3 is excluded.

Throughout the argument we choose disjoint thin annuli preserving
the nesting of the selected orbits. Two nested cycles enclose the
same equilibrium, since the outer one contains the interior of the
inner one and encloses only one equilibrium. Cycles with disjoint
interiors enclose distinct equilibria.

By \cite[Theorem~1.2]{Z} the second nest consists of a single cycle.
Its displacement must change sign. Suppose instead that the
singleton is semistable. If the displacement changes sign at both
selected cycles of the first nest, they persist under a rotation
splitting the singleton. If either is semistable, split that one
simultaneously with the singleton. Even if both are semistable and the other disappears,
the chosen one alone gives two cycles. In either case both nests now
contain at least two cycles, contrary to the same theorem.

Apply Lemma~\ref{lem:four} to one cycle from each nest to obtain
$F_j\to F$ with four distinct simple real finite equilibria.
If the displacement changes sign at both selected cycles in
the first nest, all three sign changes persist for large $j$, contradicting
\cite[Theorem~5.4]{Z}. Otherwise split one semistable cycle in the
first nest by a small constant output rotation $R_\theta$.
Again the other cycle in that nest may disappear. The two new sign
changes and the one in the second nest suffice.

Fix this angle and choose three disjoint thin annuli with their
transverse intervals for $R_\theta F$. Only now take $j$ large.
The fields $R_\theta F_j$ have the same four equilibria as $F_j$
because $R_\theta$ is invertible. The three sign changes persist,
giving two nested cycles and a third with interior disjoint from
both. This again contradicts \cite[Theorem~5.4]{Z}.
\end{proof}

\section{Which cycles can a kinetic chart retain?}\label{charts}
Call an invertible affine chart, with either time direction,
\emph{inward} if the new field satisfies \eqref{faces}, and
\emph{kinetic} if its face coefficients are nonnegative. A kinetic chart need not
place the cycles of interest in the positive quadrant \cite[discussion before
Definition~3.3 and \S3.2.1]{PVE}. Consider
\begin{equation}\label{classical}
 P=\lambda x-y-Ax^2+cxy+y^2,\qquad Q=x(1+dx-My).
\end{equation}
For Shi's example (the Songling system) use the parameters of
Galias and Tucker \cite[Eq.~(1) and Theorem~1]{GT},
\[
 A=10,\quad d=1,\quad c=5+\delta,\quad M=25-8\varepsilon+9\delta,
 \qquad(\delta,\varepsilon,\lambda)=(-10^{-13},-10^{-52},-10^{-200}).
\]
There are exactly four cycles, three around $(0,0)$ and one around
$(0,1)$. For Chen and Wang \cite{CW} we use the form of Yu and
Zeng \cite[Eq.~(12)]{YZ},
\[
 A=3,\quad d=2/9,\quad M=3,\quad c=1-\delta_1,\quad\lambda=-\delta_2.
\]
The inequalities below hold throughout $|\delta_i|\leq1/10$.
The four-cycle construction uses suitably chosen small positive
parameters. The count is not asserted throughout the box.

\subsection{The obstruction}
No inward chart retains all four cycles in $\K$, by Theorem A.
In fact no such chart even places both foci in $\K$. To see this,
put $k=1/M$ and $h=d/M$. The nullcline $Q=0$ consists of $x=0$
and $y=k+hx$. On the first line the equilibria $(0,0),(0,1)$
have Jacobian determinants $1,M-1$, respectively. On the second,
$P=c_2x^2+c_1x+c_0$, with
\[
 c_2=-A+ch+h^2,\qquad c_1=\lambda-h+ck+2kh,\qquad c_0=k^2-k.
\]
For Songling, $24<M<26$ and $4<c<5$ give $c_2<-9$,
$|c_1|<1/5$ and $c_0<-1/30$, so the discriminant is negative.
For Chen and Wang the discriminant is
\[
 \left(-\delta_2+\frac{1-\delta_1}{3}-\frac{2}{81}\right)^2
 +\frac89\left(-3+\frac{2(1-\delta_1)}{27}+\frac4{729}\right).
\]
It is convex, so its maximum on the box occurs at a corner.
There $|c_1|\leq179/405<1/2$ and $c_2\leq-10618/3645<-2$,
giving strict negativity again.

The only finite equilibria thus both have index $+1$. An affine
change of coordinates, even one reversing orientation, conjugates
the linearization, and time reversal negates it. Neither operation
changes the determinant in dimension two, hence neither changes
these indices. If both equilibria were in $\K$, a sufficiently
large coordinate triangle would have boundary winding number two,
contrary to Lemma~\ref{triangle}.

\subsection{Retaining the origin nest}
Set $t=20$, take $X=x-t(y-k)$, $Y=k-y$, and reverse time.
The inverse is $x=X-tY$, $y=k-Y$. The new field $G=(-P+tQ,Q)$
in these coordinates satisfies
\begin{align*}
 G_2(X,0)&=dX^2,\\
 G_1(0,Y)&=k(1-k)+\left[-1+t\lambda+(2+ct)/M\right]Y\\
 &\hspace{20mm}+\left[dt^3+(A-M)t^2-ct-1\right]Y^2 .
\end{align*}
For Songling the last two coefficients exceed
$-1-20\cdot10^{-200}+82/26$ and $8000-16\cdot400-5\cdot20-1$,
respectively. For Chen and Wang they are at least $-3+20/3$ and
$16000/9-23$. These bounds and $k(1-k)$ are positive. The chart
is therefore kinetic.

The foci map to $(tk,k)$ and $(t(k-1),k-1)$. A cycle surrounding
the first point meets a ray from it to infinity in $\K$. From a point of
intersection up to a possible first exit, local Lipschitz continuity on
a compact rectangle and the face signs give $G_i\geq-LX_i$ for
$X_1=X$, $X_2=Y$. Thus $X_i(s)\geq X_i(0)e^{-Ls}$, excluding
the exit. Periodicity puts the whole cycle in $\K$. By convexity, no
cycle surrounding the second point can lie entirely in $\K$. This rational
chart retains exactly three cycles for the fixed Songling field
and retains the three reported origin cycles for Chen--Wang.

\section{Realizing two occupied nests}\label{example}
Set $\mu=10^{-12}$. In Table~\ref{rates} each product and its
adjacent rate specify one reaction from the reactant at left.
A dash means no reaction, whereas $\varnothing$ denotes the empty
complex.

\begin{table}[ht]
\caption{A network attaining one positive cycle in each nest.}
\label{rates}
\centering
\begin{tabular}{ccrcr}
\toprule
Reactant & Product changing $X$ & Rate & Product changing $Y$ & Rate\\
\midrule
$\varnothing$ & --- & --- & $Y$ & $10+3\mu$\\
$X$ & $\varnothing$ & $2$ & $X+Y$ & $2+\mu$\\
$Y$ & $X+Y$ & $1$ & $\varnothing$ & $10+3\mu$\\
$2X$ & $3X$ & $4$ & $2X+Y$ & $16-2\mu$\\
$X+Y$ & $Y$ & $4$ & $X$ & $20-2\mu$\\
$2Y$ & $X+2Y$ & $1$ & $3Y$ & $8$\\
\bottomrule
\end{tabular}
\end{table}

The rate polynomials are
\begin{align*}
 P&=4x^2-4xy+y^2-2x+y,\\
 Q&=(16-2\mu)x^2-(20-2\mu)xy+8y^2+(2+\mu)x-(10+3\mu)y+10+3\mu.
\end{align*}
Both are unchanged under $T(x,y)=(3-x,5-y)$. As $DT=-I$, this
reflection reverses time. It exchanges $p=(1,2)$ and $q=(2,3)$,
two equilibria with Jacobian determinant $2+\mu$ and traces
$-\mu$ and $\mu$, respectively. Thus a repelling cycle near $p$
will give an attracting cycle near $q$.

To locate the other equilibria put $t=x-1$, $w=y-x-1$. Then
\[
 P=(t-w)(t-w-1),\qquad Q-4P=w[(2+\mu)(2t-1)+4w].
\]
With $c=(2+\mu)/(8+2\mu)$ the remaining solutions have $(t,w)=(c,c)$
and $(1-c,-c)$. Both are saddles with determinant $-(2+\mu)$.

\subsection{An annulus at a fixed rational parameter}\label{annulus}
\begin{proof}[Proof of the eleven-reaction assertion of Proposition C]
Use $u=x-1$, $v=2x-y$ near $p$, and set $r^2=u^2+v^2/2$.
In these coordinates $F=(\dot u,\dot v)$ is given by
\[
 \dot u=-v+v^2,\qquad
 \dot v=2u-8u^2+12uv-6v^2+\mu(u-v)(1-2u).
\]
We seek an energy whose derivative is approximated by
$-\mu r^2+24r^4$ on the scale $r^2$ of order $\mu$. These balance at $r^2=\mu/24$, suggesting
levels on either side. Take
\begin{align*}
 E={}&r^2+\tfrac{\mu}{2}(u^2-uv)-\tfrac{32}{3}u^3-6uv^2-\tfrac73v^3\\
     &+24u^4+12u^3v+30uv^3+\tfrac32v^4 .
\end{align*}
For $0<r\leq R=1/(2\cdot10^6)$, direct polynomial bounds give
\begin{equation}\label{bounds}
\begin{aligned}
 |E-r^2|&<r^2/1000,& uE_u+vE_v&>1999r^2/1000,\\
 |\dot E+\mu r^2-24r^4|&<\mu r^2/20,&
 u\dot v-v\dot u&>199r^2/100 .
\end{aligned}
\end{equation}
At the stated value of $\mu$, expand the four remainders
\[
 E-r^2,\quad uE_u+vE_v-2r^2,\quad \dot E+\mu r^2-24r^4,\quad
 u\dot v-v\dot u-2r^2.
\]
Collect like terms. For each remainder $\sum a_{ij}u^iv^j$ use
\begin{equation}\label{major}
 \frac{|\sum a_{ij}u^iv^j|}{r^h}
 \leq\sum |a_{ij}|\,2^j R^{i+j-h}
 \qquad (i+j\geq h)
\end{equation}
with $h=2$, since $|u|\leq r$ and $|v|\leq2r$.
The four sums are less than $1/1000,1/1000,\mu/20,1/100$,
respectively.

Consider the annulus $\mu/32\leq E\leq\mu/16$ inside $r\leq R$.
The radial derivative in \eqref{bounds} is positive, and at $r=R$
we have $E>\mu/16$. Each bounding level is therefore a smooth
simple closed curve meeting each ray once. On $E=L$,
\[
 1000L/1001\leq r^2\leq1000L/999.
\]
Consequently $\dot E/r^2$ is negative on the inner boundary and
positive on the outer one. Indeed, dividing by $\mu$ as well, an
upper bound on the inner level is $-1+24000/(32\cdot999)+1/20<0$,
and a lower bound on the outer level is
$-1+24000/(16\cdot1001)-1/20>0$. The annulus traps the backward
flow. The angular inequality excludes equilibria there, so the
Poincar\'e--Bendixson theorem gives a periodic orbit in its interior.

To verify isolation and stability, let $\phi=12u+6v+36u^2$. Then
\[
 \operatorname{div}F-\nabla\phi\cdot F+\mu-48r^2
  =\mu(-4u+6v+12u^2-12uv)-72uv^2.
\]
The right side has absolute value less than $\mu/20$ by
\eqref{major} with $h=0$. Throughout the annulus,
\[
 \operatorname{div}F-\nabla\phi\cdot F
 \geq \mu\left(-1+\frac{48000}{32\cdot1001}-\frac1{20}\right)
 >\frac{\mu}{3}.
\]
Over a period the derivative of $\phi$ integrates to zero.
The nontrivial Floquet multiplier is the exponential of the
integral of the divergence and hence exceeds one. The orbit is
repelling and hyperbolic. It is unique in this annulus. Indeed,
the angular inequality makes every periodic orbit there wind
around the hole. Between two such orbits $e^{-\phi}F$ would have
positive divergence and zero boundary flux.

Reflection gives the attracting cycle near $q$. The bounds on
$r^2$ place both orbits in
\[
 \frac{17}{10^8}<\sqrt{u^2+v^2/2}<\frac{26}{10^8},
 \qquad
 (u,v)=
 \begin{cases}
 (x-1,2x-y)&\text{near }p,\\
 (2-x,1-2x+y)&\text{near }q.
 \end{cases}
\]
These enclosures are disjoint and lie in $\K$. Theorem A gives
uniqueness in each nest in $\K$. As there are four distinct real
finite equilibria, \cite[Theorem~5.4]{Z} gives uniqueness in each
nest in the whole plane.
\end{proof}

\subsection{A realization with eight reactions}\label{eight}
We seek affine coordinates in which the two mixed coefficients
agree, so a single reaction supplies both terms. We also eliminate
the linear term in the first concentration from the second equation.
The size limits remain two molecules per reactant complex and
three per product complex.

Keep $\mu=10^{-12}$ and write $R=1/(2\cdot10^6)$ as above. For $2\leq k\leq3$ put
\begin{align*}
 b&=k+6-(6+\mu)/k,&
 a&=(12+3\mu-k-b)/(12+2\mu),\\
 C&=(1-a)(10+3\mu-(8+2\mu)a),&
 U&=8+2\mu-(12+2\mu)k+(6+k)k^2.
\end{align*}
The function $b$ increases from $5-\mu/2$ to $7-\mu/3$, so
$0.16<a<0.42$ and $C>0$. Also $U\geq4-4\mu>0$.
Choose a zero in $(2,3)$ of
\[
 H(k)=(16+4\mu)a-(18+5\mu)+kb.
\]
Such a zero exists since direct substitution gives
$H(2)<-1$ and $H(3)>5$.

Set $z=2x-y$, $\xi=x-a$ and $\eta=(k\xi-z)/b$. This affine
change has determinant $1/b$. On the first annulus, the bounds
of Section~\ref{annulus} give $x\geq1-R$ and $z\leq2R$.
Since $T$ sends $z$ to $1-z$, on the reflected annulus
$x\geq2-R$ and $z\leq1+2R$. Both map into $\xi,\eta>0$.
As $\dot\xi=P$ and $b\dot\eta=Q+(k-2)P$, substitution gives
\begin{align*}
 \dot\xi&=-k\xi+b\eta+k^2\xi^2-2kb\xi\eta+b^2\eta^2,\\
 \dot\eta&=C/b-b\eta+(U/b)\xi^2-2kb\xi\eta+(k+6)b\eta^2.
\end{align*}
Before imposing $H(k)=0$ the second component contains
the additional term $\xi H(k)/b$. The mixed coefficient in
$\dot\eta$ reduces to $-2kb$ because $12+2\mu-2k(k+6)=-2kb$. Writing $X_1,X_2$ for the new species
and putting the rates over the arrows, we obtain exactly these
equations from
\[
\begin{array}{llll}
 \varnothing\xrightarrow{C/b} X_2 &
 X_1\xrightarrow{k}\varnothing &
 X_2\xrightarrow{b} X_1 &
 X_1+X_2\xrightarrow{2kb}\varnothing\\[4pt]
 2X_1\xrightarrow{k^2}3X_1 &
 2X_1\xrightarrow{U/b}2X_1+X_2 &
 2X_2\xrightarrow{b^2}X_1+2X_2 &
 2X_2\xrightarrow{(k+6)b}3X_2 .
\end{array}
\]
All rates are positive and algebraic. Affine conjugacy preserves the two
hyperbolic cycles, their stability and the equilibria they surround.

Rational rates also exist on the same eight arrows. The two
return displacements have simple zeros by hyperbolicity, so both
cycles persist for all nearby rate vectors by the implicit function
theorem. Taking disjoint thin annuli inside the open quadrant
keeps the cycles positive, with their respective simple equilibria
inside. This open set of rate vectors contains positive rational
vectors. Only the displayed algebraic rates are asserted to give
the exact affine conjugacy.

\section{A check against the focal formula of Rousseau and Schlomiuk}
Return to the eleven-reaction field of Table~\ref{rates}.
Its reflection $T$ pairs each cycle with a cycle in the other nest. In this symmetric setting the general
distribution theorem \cite[Theorem~1.2]{Z} alone thus bounds the
number in each nest by one. The local calculation below checks
the normalization of the energy estimate independently of the
existence proof at $\mu=10^{-12}$.

At $\mu=0$ put $u=U-V/\sqrt2$, $v=U+\sqrt2\,V$ and
$\tau=\sqrt2\,t$. In the new time the field belongs to the family
\[
 \frac{dU}{d\tau}=-V+2UV+\alpha V^2,\qquad
 \frac{dV}{d\tau}=U-U^2+\beta V^2
\]
with $\alpha=-4\sqrt2$, $\beta=-10$. The rotation $x=-V,\ y=U$
gives equation (4.1) of Rousseau and Schlomiuk \cite{RS} with
$(a,b,c,d)=(-\beta,0,\alpha,-2)$. Their equation (4.5) gives
the cubic radial coefficient $\alpha(1+\beta)/4$. The two zero
branches give centers, in agreement with their proposition on
p.~14. For $\alpha=0$ reflection in $V=0$ reverses time, and
for $\beta=-1$ the field is Hamiltonian.

Here the coefficient is $9\sqrt2$. Since
$r^2=3(U^2+V^2)/2$, conversion to the original time and radius
gives $\sqrt2\,(9\sqrt2)/(3/2)=12$. This is the cubic radial
coefficient corresponding to the term $24r^4$ in $\dot E$.
The focal formula and the center conclusion are classical.

\section{Discussion}\label{discussion}
When two nests contain positive limit cycles, the axis inequalities
and the quadratic degree bound determine both counts. Neither ingredient
can simply be dropped. The unrestricted examples in
Section~\ref{charts} exhibit the split $(3,1)$. At degree three,
two preprints by Besevic report trimolecular networks with nine and ten cycles,
including a split of six and four in the reversible example
\cite{Nine,Ten}. The construction
of four algebraic cycles by Plesa, Erban, Gasull and Craciun
\cite[\S4]{PEGC} has degree four.

Figure~\ref{fig:index} also shows where the argument stops.
Nested contours enclose the same equilibrium, so an outer contour
contributes no new index. Three positive cycles are known to occur.

\medskip
\pdfbookmark[2]{Open Question 7.1. Four cycles around one equilibrium}{question-one}
\noindent\textbf{Open Question 7.1. Four cycles around one equilibrium}\par\nobreak
\noindent
Can a system in $\Snet$ have at least four positive limit cycles
around a single equilibrium? A positive answer would raise the
known lower bound. A negative answer would give $S(2)=3$.

\medskip
\noindent\textbf{Reaction count.}
The same two cycles can be realized with different numbers of
reactions. A lower bound excludes whole families of small
networks from the search for two positive cycles with disjoint
interiors. With at most two molecules per reactant complex and
three per product complex, eight reactions suffice even with
rational rates.

\newpage
\noindent\textbf{Lower bound.}
A two-species mass-action network with at most two molecules per
reactant complex and three per product complex needs at least
five reactions for two positive limit cycles with disjoint interiors.
We deduce this from the computational classification of Banaji,
Boros and Hofbauer \cite{BBH} and the following observation.

To apply their results we need two nondegenerate positive
equilibria. Take an equilibrium $p$ inside either cycle. One exists
by the index theorem. If
$DF(p)$ had a real eigenvector $v$, quadraticity would give
\[
 \det(v,F(p+tv))=ct^2
\]
for some real $c$. If $c\ne0$, every crossing of this line by the
cycle would have the same direction. If $c=0$, the line would be
invariant. Neither is possible for a closed orbit surrounding $p$.
Thus each enclosed equilibrium has nonreal eigenvalues, positive
determinant and index $+1$. The index sum is one, so there is
exactly one in each interior.

The reaction vectors span the plane, since otherwise all trajectories
lie in affine lines. The reaction rates at either equilibrium give a
strictly positive vector in the kernel of the stoichiometric matrix.
Thus the network has rank two and is dynamically nontrivial.
By \cite[Theorem~12]{BBH}, a two-species network of rank two
with fewer than four distinct reactant complexes has at most
one nondegenerate positive equilibrium. Four reactions would
therefore require four distinct reactants. Under the two size
limits the classification in \cite[Lemma~21, Theorem~22 and Remark~23(f--h)]{BBH} gives
5,897 classes. Of these, 33 admit no positive nondegenerate
equilibrium. The computational checks in \cite[Remark~23(g,h)]{BBH}
give at most one
positive equilibrium in 5,030 classes and opposite determinant
signs at any pair of positive equilibria in the remaining 834.
Thus the classification excludes four reactions.

\medskip
\pdfbookmark[2]{Open Question 7.2. The fewest reactions for two occupied nests}{question-two}
\noindent\textbf{Open Question 7.2. The fewest reactions for two occupied nests}\par\nobreak
\noindent
For two positive limit cycles with disjoint interiors, is the
minimum number of reactions five, six, seven or eight? Here we
allow at most two molecules per reactant complex and three per
product complex.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result and claim in this paper and assumes full responsibility for its correctness.

\appendix
\section{Reproducing the calculations}
The supplement \texttt{quadratic-kinetics-companion-v1.1.tar.gz}
contains the eleven-reaction example. To verify the download,
use the SHA-256 digest
\begin{center}
\small\texttt{b309af347a26b3943777c22b210ec2df2966a7b69178073be25796bf0a14699c}
\end{center}
\noindent
For provenance only, the SHA-256 digest of the undistributed
signed research archive is
\begin{center}
\small\texttt{c2fbe509eca55e9c2d366d39f6dc97a2ebfc9898799d40f3db9a0f01ac3d880e}
\end{center}
\noindent
The public edition changes the directory name, explanatory notes,
one output label in \texttt{focal.py} and its receipt, and the manifest.
The reaction data, parameters and calculations are unchanged.

The files \texttt{THEOREM.md},
\texttt{CHARTS.md} and \texttt{ENCLOSURES.md} explain the proof,
the changes of coordinates and the annulus estimates, respectively.

From the extracted directory run \texttt{python3 replay.py} with
Python 3.10 or later, assertions enabled and SymPy installed.
With Python 3.14.4 and SymPy 1.14.0, the full run took about
16 seconds on one CPU core and the exact checks about five seconds.
The runner checks 16 file digests in \texttt{SHA256SUMS} and
compares five outputs byte for byte. For a shorter exact check,
run \verb|python3 replay.py --exact-only|. This runs
\texttt{certify.py} for Table~\ref{rates} and \eqref{bounds},
\texttt{seeds.py} for the two charts and \texttt{focal.py}
for the symmetric family. The eight-reaction calculation is given in full in
Section~\ref{eight}. The polynomial remainder bounds in
Section~\ref{annulus} can also be checked directly by \eqref{major}.

The survey is exploratory. In 27 of 131 fields the sampled return
displacement changed sign near each focus. None showed two brackets
at one focus and one at the other. On the initial mesh 2,818
turns failed the integration criteria in the README. Finite meshes
can miss close or tangential zeros. The separate \texttt{calibration.py}
found three brackets in one nest of the unrestricted field
\cite[Eq.~(20)]{YZ}. Use \verb|python3 survey.py --rows| to list
the fields. No proof depends on the survey.

\end{document}